\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,graphicx,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Normal Lambert expansions and sparse recovery},
 pdfsubject={Block frequencies and determination of multiplicities at an exact prescribed sum}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\Da}{\mathcal D}
\newcommand{\ee}{\mathrm e}

\newcommand{\norm}[1]{\left\|#1\right\|_{\R/\Z}}
\newcommand{\thm}[1]{\hyperref[#1]{Theorem~\ref*{#1}}}
\newcommand{\lem}[1]{\hyperref[#1]{Lemma~\ref*{#1}}}
\newcommand{\sect}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\prop}[1]{\hyperref[#1]{Proposition~\ref*{#1}}}
\begin{document}
\begin{center}
{\fontsize{17}{20}\selectfont\bfseries Normal Lambert expansions and sparse recovery\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Take zero, one, two or three copies of each fraction \(1/(2^n-1)\)
and record the number taken at each position. We prove that the
selected fractions can sum to exactly \(1/2\) while every possible
block of length \(s\) occurs in the record with limiting frequency
\(4^{-s}\) for all \(s\ge1\). There are continuum many such records,
yet we can distinguish them by reading an arbitrarily sparse set
of positions. One such set works for every prescribed sum.
With the same four choices for \(1/2^n\), no rational sum admits
even one such normal representation.

More generally, allow \(0,\ldots,bk-1\) copies of each \(1/(b^n-1)\)
for integers \(b,k\ge2\). For each sum strictly between zero and the
maximum, the sequences of choices, encoded in base \(bk\), have Hausdorff
dimension \(\log k/\log(bk)\). Almost every sequence in the corresponding
Hausdorff measure is normal. We also show how to delete an arbitrarily
sparse set of indices, once for all integer bases \(b\ge2\). On the
remaining indices, every bounded sequence of signed integers \(c_n\)
with infinitely many nonzero entries gives a transcendental sum
\(\sum c_n/(b^n-1)\).
\end{abstract}

\section{How much of an expansion must we see?}\label{intro}

Take up to three copies of each term in the list
\[
             1,\qquad \frac13,\qquad \frac17,\qquad
             \frac1{15},\qquad \frac1{31},\qquad \ldots
\]
and write down the number of copies taken at each position.
Can the selected fractions sum to exactly \(1/2\) while every finite pattern in this record
occurs as often as it would under independent uniform choices?

We must skip 1 and can take at most one copy of \(1/3\). Yet we can
arrange for each of the four choices to occur a quarter of the time,
each of the sixteen successive pairs a sixteenth of the time, and so
on for every block length simultaneously. We call such a record
\emph{normal}. There are continuum many ways to obtain a sum of
\(1/2\) with a normal record.

Suppose someone picks one of those records. How much of it must we
see to tell which one they picked? We can specify an infinite list
of positions in advance, with as few as \(\log\log N\) among the
first \(N\) for all large \(N\), or with any slower growth tending
to infinity. The entries on that list determine the entire record.
The same list works for any exact sum we are told, even if the
record has no regular frequencies at all.

How can these facts coexist? Normality counts patterns at consecutive
positions. By itself it gives no rule for predicting one choice from
others. The arithmetic of the denominators ties together choices
at widely separated positions. For example, taking one copy of \(1/7\)
contributes at binary places \(3,6,9,\ldots\), since
\(1/7=2^{-3}+2^{-6}+2^{-9}+\cdots\). We will use these repetitions twice.
They allow all the prescribed frequencies to coexist with an exact sum,
and they let us read an early choice from much later ones. In
\sect{example}, knowing that the sum is \(1/2\), we recover the
seventeenth choice from 165 later entries.

\subsection{Results}

Let \(b\ge2\) be the integer base and \(q\ge2\) the number of
choices per term. For a record \(a\) with digits
\(a_n\in\Da_q=\{0,\ldots,q-1\}\), write
\[
     w_n=\frac1{b^n-1},\qquad E_b=\sum_{n\ge1}w_n,\qquad
     S_b(a)=\sum_{n\ge1}a_n w_n,\qquad
     z_q(a)=\sum_{n\ge1}\frac{a_n}{q^n}.
\]
Thus \(S_b(a)\) is the sum we want to prescribe, while \(z_q(a)\)
just stores the record as a number in \([0,1]\). For instance, the
record beginning \(0,0,3,0,1,1\) gives
\[
 S_2(a)=\frac37+\frac1{31}+\frac1{63}+\sum_{n>6}a_n w_n,
 \qquad z_4(a)=(0.003011\ldots)_4.
\]
Normality refers to the record of choices, even when the sum is a
rational number. For every \(s\ge1\) and \(u\in\Da_q^s\) we require
\[
 \lim_{N\to\infty}\frac1N
   \#\{1\le n\le N:(a_n,\ldots,a_{n+s-1})=u\}=q^{-s}.
\]
Occurrences may overlap. We use \(\N=\{1,2,\ldots\}\) and denote
Hausdorff measure of dimension \(\alpha\) by \(\HH^\alpha\).

\begin{theorem}[Normal representations]\label{normal}
Let \(b,k\ge2\) be integers, \(q=bk\) and \(\alpha=\log k/\log q\).
For every \(0<x<(q-1)E_b\), put
\[
        C_x=\{z_q(a):a\in\Da_q^{\N},\ S_b(a)=x\}.
\]
Then \(0<\HH^\alpha(C_x)<\infty\), and the nonnormal records in
\(C_x\) have \(\HH^\alpha\)-measure zero.
The number of length-\(n\) prefixes admitting a normal continuation
of sum \(x\) is of order \(k^n\), as is the number admitting any
continuation of that sum. The constants may depend on \(b,k,x\).
\end{theorem}

In the opening example, prescribing the sum reduces \(4^n\)
possible prefixes to order \(2^n\). Requiring a normal continuation
leaves the order unchanged. With six choices, the number that survive
depends on which list we use. For any fixed interior sum it is of
order \(3^n\) for \(1/(2^n-1)\) and \(2^n\) for \(1/(3^n-1)\).
The dimensions are \(\log 3/\log 6\) and \(\log 2/\log 6\)
respectively.

Here is the recovery statement for the four choices. We give the
general version in \sect{universal}. Write \(U(X)=\#(U\cap[1,X])\)
for a set \(U\subseteq\N\).

\begin{theorem}[Sparse recovery]\label{recovery}
For every function \(h(X)\to\infty\) there is an infinite \(U\subseteq\N\)
containing \(2\), with \(U(X)\le h(X)\) for all sufficiently large \(X\),
such that the following holds. For any two distinct records \(a,a'\)
over \(\Da_4\) with \(S_2(a)=S_2(a')\) and \(a_2=a'_2\),
\begin{equation}\label{lower}
   \liminf_{X\to\infty}
   \frac{\#\{n\in U:n\le X,\ a_n\ne a'_n\}}{U(X)}>0 .
\end{equation}
\end{theorem}

The same \(U\) works for all real sums and requires no normality
assumption. If we know the sum and \(a_2\) exactly and the proportion of
errors among the first \(m\) observations tends to zero, there can be only
one compatible record. Two candidates would disagree only where at least
one disagrees with the observations. The positive bound in
\eqref{lower} can depend on the pair. The observations form an infinite
sequence, and their positions can be very far away.

\subsection{Why protect the second choice?}\label{protect}

We can start in either of the following ways and still make \(1/2\)
with the very same tail.
\begin{center}
\begin{tabular}{@{}lccccccr@{}}
\toprule
Term & \(1\)&\(1/3\)&\(1/7\)&\(1/15\)&\(1/31\)&\(1/63\)& Sum so far\\
\midrule
Copies in the first record  &0&1&0&2&0&0& \(7/15\)\\
Copies in the second record &0&0&2&2&0&3& \(7/15\)\\
\bottomrule
\end{tabular}
\end{center}
Indeed \(1/3=2/7+3/63\). The remaining \(1/30\) lies strictly
between zero and \(3\sum_{n>6}w_n\), so the tail can even be chosen
normal by the proof of \thm{normal}. A finite number of errors could
therefore hide the difference. If we want one protected position
to work for all sums, it must also distinguish one copy of \(1\)
from three copies of \(1/3\). The only position common to the two
sets of differences is 2. We prove its sufficiency in
\sect{finite}. With just zero, one or two copies no position needs
protection.

\subsection{What changes when we subtract one?}\label{ordinary}

Replace each \(1/(2^n-1)\) by \(1/2^n\), retaining all four choices.
An ordinary carry now replaces \(1,0\) by \(0,2\) at any two adjacent
positions. Any sample missing two consecutive positions fails to
distinguish all records, even when we know the exact sum.

There is also a reversal for normality. Write
\(a_n=U_n+2V_n\) in bits. A normal record makes all blocks of
pairs \((U_n,V_n)\) occur with the fair frequencies. Reading those
blocks as binary rectangles, this means that
\[
       \big(\{2^m z_2(U)\},\{2^m z_2(V)\}\big),\qquad m\ge0,
\]
is uniformly distributed in the unit square. Braces denote fractional
parts. The sum of the first coordinate and twice the second, taken
modulo one, must then be uniformly distributed too. But if the
ordinary sum \(z_2(U)+2z_2(V)\) is rational, its successive doublings
visit only finitely many points modulo one.

In fact, with \(bk\) choices and ordinary weights \(1/b^n\),
an interior sum has a normal record exactly when its fractional
part is normal in base \(b\) (\prop{geo}). For the Lambert
weights the repetitions at multiples of each position remove
this restriction. In the binary example one earlier choice can
cancel a Fourier average that the ordinary weights leave untouched.
With other numbers of choices we may need many such contributions
acting together.

\subsection{Relation to earlier questions}\label{earlier}

\href{https://www.erdosproblems.com/257}{Erd\H{o}s Problem~257}
\cite[p.~105]{E88} asks whether every infinite selection from the
original list, with at most one copy per term, has irrational sum.
Our earlier work asked how few copies suffice. In all sufficiently
large integer bases \(b\), we obtained an infinite representation
of \(1/b\) with at most \(b-1\) copies of each \(1/(b^n-1)\)
\cite[Theorem~1]{Copies}. In base two we obtained every
\(0<x<2E_2\) with at most two copies, using the second copy
very rarely after an initial segment \cite[Theorem~3]{Rare}.

Here we ask how much freedom remains once the sum is fixed.
A normal four-choice record takes three copies a quarter of the
time. It is the \emph{observations} that can be rare.

Suppose we are allowed to delete a few indices before anyone makes
a selection. For single copies there is an easy way to exclude even
all algebraic sums of infinite selections. Each term outweighs all
later terms combined, so at each base a given total determines at
most one selection \cite[Remark~4.1]{KT}. Enumerate the resulting
infinite selections over all bases and algebraic targets. From the
\(i\)-th selection delete one index, larger than all previous deletions
and so large that \(h(X)\ge i\) from there on. This works for any
prescribed \(h(X)\to\infty\).

Allow repetitions and this argument breaks down. Just one target,
\(1/2\), already has uncountably many representations. Recovery lets
us deal with all of them, even allowing subtraction.

\begin{corollary}[Sparse deletion]\label{deletion}
For every \(h(X)\to\infty\) there is an infinite set \(U\subseteq\N\)
with \(U(X)\le h(X)\) eventually such that
\[
                       \sum_{n\notin U}\frac{c_n}{b^n-1}
\]
is transcendental for every integer \(b\ge2\) and every bounded
sequence of signed integers \(c_n\) with infinitely many nonzero
entries outside \(U\).
\end{corollary}

In fact we may prescribe any countable set of forbidden real totals
before choosing \(U\). By \thm{all}, every bounded integer record
of infinite support giving a forbidden total must be nonzero on a
positive lower proportion of the observed positions. This still leaves
the original question for the undeleted binary list open.

For geometric weights, Baker and Kong \cite[Theorems~1.1--1.2
and \S6]{BK} obtain uniform frequencies at a fixed block length,
or the occurrence of every word, under hypotheses on the
contractions of a self-similar system. They ask for a specific
system in which every interior point has a normal coding. In
\sect{geometric} we give examples with binary digits and weights
\(2^{-n/r}\) for every integer \(r\ge2\).

\section{Splitting a prescribed sum}\label{splitting}

For \(q=bk\), separate the remainder and quotient on division by \(b\).
We can write each choice uniquely as
\[
                 a_i=B_i+bD_i,\qquad
                 B_i\in\Da_b,\quad D_i\in\Da_k .
\]
For example, in base three with six choices, \(a_i=5\) gives
\(B_i=2\) and \(D_i=1\). We call \(D\) the free row. Choose its
digits independently and uniformly from \(\Da_k\), and write \(\nu\)
for this product probability. Abbreviate \(S=S_b\). The remaining
row \(B\) must supply exactly
\[
                       y=x-bS(D).
\]
We shall see that there is at most one such row, and that the chance
it exists is positive for every interior \(x\). This explains the
factor \(k\) in the prefix count. The harder question is why the
resulting pairs \((B_i,D_i)\) have uniform block frequencies even
though the entire row \(B\) is forced by \(D\).

\subsection{One row of digits}\label{one}

A row \(B\) uses digits \(0,\ldots,b-1\). Put
\[
     K_s=\left\{\sum_{i>s}B_i w_i:B_i\in\Da_b\right\},
     \qquad T_s=(b-1)\sum_{i>s}w_i,\qquad K=K_0 .
\]
The smallest closed interval containing \(K_s\) is \([0,T_s]\).
We use \(|\cdot|\) for Lebesgue measure in the indicated dimension.
For the binary set see Cook \cite[Theorem~1.8]{Cook}. We include
the argument for general \(b\), extending the separation observation
of Kova\v{c} and Tao \cite[Remark~4.1]{KT}.

\begin{lemma}\label{K}
Each \(u\in K\) comes from a unique row \(B\). For \(s\ge0\),
\[
             |K_s|=b^{-s},\qquad
             b^{-s}<T_s\le\frac{b^{-s}}{1-b^{-(s+1)}}.
\]
Lebesgue measure on \(K\) becomes uniform measure on \([0,1]\)
under \(S(B)\mapsto z_b(B)\).
\end{lemma}
\begin{proof}
Bound the factors \(1/(1-b^{-i})\) in \(w_i=b^{-i}/(1-b^{-i})\)
to obtain the displayed inequalities. For \(i\ge1\),
\(w_{i+j}<b^{-j}w_i\) for \(j>0\), whence \(T_i<w_i\).
Thus the first unequal digit decides the order. More precisely,
two distinct partial sums through \(s\), first differing at \(i\),
are separated by at least \(w_i-T_i+T_s>T_s\).

Fixing the digits at \(s+1,\ldots,n\) gives \(b^{n-s}\) disjoint
intervals of length \(T_n\) as the prefixes vary. Their unions
decrease to \(K_s\), so \(|K_s|=\lim_n b^{n-s}T_n=b^{-s}\).
In particular the set in \(K\) specified by a prefix of length
\(s\) has the same measure as the corresponding base-\(b\) interval. This proves
the measure assertion.
\end{proof}

\subsection{How much can the free row concentrate?}\label{concentrate}

Let \(A_x=\{D:y\in K\}\), the event that \(B\) exists. A
\emph{cylinder through \(n\)} fixes the first \(n\) digits of \(D\)
and leaves all later choices unrestricted. On this cylinder the
possible values of \(y\) lie in an interval of length at most
\[
                 b(k-1)\sum_{i>n}w_i=O_{b,k}(b^{-n}).
\]
By \lem{K} the possible partial sums of \(B\) through \(n\) are
separated by more than \(b^{-n}\), and must lie within \(T_n\) of
some such \(y\). Thus there are \(O_{b,k}(1)\) possible \(B\)-prefixes
per cylinder.

In the opening example \(k=b=2\), and \(S(D)\) is distributed
according to Lebesgue measure on \(K\). For \(k<b\), the \(k^n\)
prefixes of \(D\) cover its possible sums by intervals of total
length \(O((k/b)^n)\). The distribution is then singular. We need
an estimate for very short intervals that works in either case.

\begin{lemma}\label{small}
There exists \(0<\eta<1\) depending only on \(b,k\) such that,
conditionally on any cylinder through \(n\), an interval of length
\(C b^{-n-t}\) has probability \(O_{b,k,C}(\eta^t)\) of containing
\(y\), for integers \(n,t\ge0\).
\end{lemma}
\begin{proof}
Choose \(h\) so that \((k-1)/(b^h-1)<1/2\). Fix all the remaining
digits except those at \(n+h,n+2h,\ldots\) through \(n+t\).
At the first difference \(i\) between two assignments the later
free digits can offset at most
\[
          (k-1)\sum_{j\ge1}w_{i+jh}
               <\frac{k-1}{b^h-1}w_i<\frac12w_i .
\]
Their \(y\)-values therefore differ by at least
\(b w_i/2>b^{1-n-t}/2\). Only \(O_{b,C}(1)\) of the
\(k^{\lfloor t/h\rfloor}\) equally likely assignments can hit
the interval. Average over the fixed digits and take
\(\eta=k^{-1/h}\).
\end{proof}

\subsection{Hitting the required sum}\label{two}

\begin{lemma}\label{positive}
For every \(x\) in \thm{normal}, \(\nu(A_x)>0\). More generally,
any prescribed finite prefix of the combined record leaving a
remainder strictly between zero and the maximum available tail
occurs on a positive-probability subset of \(A_x\).
\end{lemma}

\begin{proof}
We first put the remaining target for \(B\) inside the interval
spanned by its possible tails. We then show that the gaps in that
interval take away less probability than we have gained.

\smallskip\noindent
\emph{Entering the interval.}
At position \(i\) the available tail
\((bk-1)\sum_{j>i}w_j\) exceeds \(w_i\), since
\((bk-1)/(b-1)>2\) and \(w_i\le2b^{-i}\).
Thus the open remainder intervals for adjacent choices overlap.
By Kakeya's interval argument \cite[p.~251]{Kakeya} we can extend
the prescribed prefix to any large depth \(d\), keeping the
remainder interior.

Complement both remaining rows if necessary, replacing
\(B_i,D_i\) by \(b-1-B_i,k-1-D_i\). This reflects the tail
about its midpoint and preserves the free probability. The
smaller remainder \(t\) satisfies, for large \(d\),
\[
 0<b^dt\le\frac{bk-1}{2(b-1)(1-b^{-d-1})}<k ,
\]
since \((bk-1)/(2(b-1))\le k-1/2\).
Append zeros to both rows up to the first \(s\ge d\) for which
\(R=b^st\ge1/(2b)\). If \(s>d\) then \(R<1/2\), so in all cases
\(1/(2b)\le R<k\).

On this scale the next two free digits \(i,j\) contribute nearly
\(i+j/b\), and the remaining \(B\)-row has capacity just over one.
We can choose \(0\le i<k\), \(j\in\{0,1\}\) so that
\begin{equation}\label{place}
              1/(2b)\le R-i-j/b\le1-1/(2b).
\end{equation}
Indeed the points \(i+j/b\) start at zero, end at \(k-1+1/b\)
and have successive gaps at most \(1-1/b\).

Condition only on the free prefix through \(s\). Ask for these
next two free digits followed by a fixed number of zeros.
For enough zeros and all sufficiently large \(s\),
\[
       \left|b^{s+1}\sum_{n>s}D_nw_n-i-j/b\right|<1/(4b) .
\]
The first two weights converge after scaling to \(1,1/b\), and
after \(a\) prescribed free digits the scaled tail is \(O_{b,k}(b^{-a})\).
Thus with probability at least a fixed \(\delta=k^{-a}>0\)
the unscaled remainder
\[
                     Y=t-b\sum_{n>s}D_nw_n
\]
lies in \((0,b^{-s})\subset[0,T_s]\).

\smallskip\noindent
\emph{Missing the gaps.}
At each level \(\ell>s\), adjacent choices of \(B_\ell\)
leave gaps of length
\[
        w_\ell-T_\ell<w_\ell-b^{-\ell}=O_b(b^{-2\ell}).
\]
Together these gaps over all levels exhaust
\([0,T_s]\setminus K_s\) by the nested intervals in \lem{K}.
Their right endpoints at a fixed level are partial sums through
\(\ell\), separated by more than \(b^{-\ell}\).
Fix the free digits through \(\ell\). The possible values of
\(Y\) lie in an interval of length \(O_{b,k}(b^{-\ell})\), so
only boundedly many level-\(\ell\) gaps can matter.
By \lem{small} with both the prefix length and the extra
precision equal to \(\ell\), their conditional probability is \(O_{b,k}(\eta^\ell)\).
The estimate applies directly to \(Y\), since it is a constant
minus \(b\) times the sum of the remaining free terms in the
chosen orientation.

Average back to the cylinder through \(s\), without conditioning
on the next \(a\) digits. All gaps together cost \(O_{b,k}(\eta^s)\).
We may take the initial depth \(d\) so large that this is less
than \(\delta\) for all \(s\ge d\). Hence \(Y\in K_s\) with
positive probability. The prescribed free prefix has positive
probability, and undoing the reflection gives the claim.
\end{proof}

For a numerical illustration take \(b=k=2\) and the prefix
\(0,0,3,0,1,1\) of \sect{intro}. The remainder is
\[
       \frac12-\frac37-\frac1{31}-\frac1{63}
          =\frac{13}{558}\in[1/64,1/32).
\]
Here we can bound the probability directly. Write \(t=13/558\)
and \(y'=\sum_{n>6}D_n w_n\). On the free prefix through 6,
the \emph{unnormalized} distribution of \(y'\) is Lebesgue
measure restricted to \(K_6\), by \lem{K}. For
\((t-1/64)/2\le y'\le t/2\), both \(y'\) and \(t-2y'\)
belong to \([0,1/64]\). Requiring both to lie in \(K_6\) costs
at most \((1+1/2)(T_6-1/64)\) in length. Since
\(T_6-1/64=\sum_{i>6}4^{-i}/(1-2^{-i})\le(4/9)4^{-6}\),
the combined prefix occurs on a set of probability at least
\(1/128-(3/2)(4/9)4^{-6}=47/6144\).

For the six choices in \sect{intro}, how many of the \(6^6\)
prefixes of length six allow a normal continuation to \(1/2\)?
The strict remainder test gives 152 in base two and 26 in base
three (\texttt{checks/verify.py} in the
\hyperref[verification]{verification archive}). An endpoint forces
a constant tail. For the interior remainders, we still have to show
that a positive probability of admissibility suffices for normality.

\section{Normality at an exact sum}\label{distribution}

Fix \(x\). We will show that for \(\nu\)-almost every \(D\) in
\(A_x\) the pairs \((B_i,D_i)\) have the uniform block frequencies.
We always measure exceptional sets using the original probability
\(\nu\). Conditioning on admissibility at the start would destroy
the independence we need.

\subsection{Testing the two rows together}\label{test}

Fix a word \(W\) of length \(a\ge1\) on \(\Da_k\). Let \(I_n\)
indicate that \(D_{n+1},\ldots,D_{n+a}\) spells \(W\).
The frequency of \(W\) is \(k^{-a}\) almost surely, by the
strong law applied on each residue class of \(n\) modulo \(a\).
Among these occurrences we want the next \(a\) digits of \(B\),
starting at the very same places, to be uniform. Put
\(\ee(t)=\exp(2\pi\mathrm i t)\). It suffices to show that
for each integer \(f\ne0\),
\begin{equation}\label{goal}
       \frac1M\sum_{0\le n<M} I_n\,\ee(f b^n z_b(B))
                   \longrightarrow0.
\end{equation}
Indeed, Weyl's criterion \cite[Satz~3, p.~319]{Weyl} on the
subsequence of occurrences gives uniform distribution modulo one.
A specified block of \(a\) digits of \(B\) occupies a base-\(b\)
interval of length \(b^{-a}\). The resulting joint frequency is
\(k^{-a}b^{-a}=q^{-a}\). An eventually constant tail of zeros
or maximal digits in \(B\) is excluded by uniform distribution.
Conversely, a normal joint record has these uniform distributions
by counting blocks, padding either row to the longer length if
necessary. All tests form a countable family.

\subsection{Computing digits from the free row}\label{boxes}

Write \(H(B)=S(B)-z_b(B)\). The repetitions that distinguish
the Lambert weights from ordinary weights give
\[
 H(B)=\sum_{i\ge1}\sum_{j\ge2}B_i b^{-ji},
       \qquad z_b(B)=x-bS(D)-H(B).
\]
To find \(B_w\), we need the first digit of the fractional part
of \(t(w)=b^{w-1}z_b(B)\). Consider how \(D_{w+1}\) enters this
calculation. Its first occurrence contributes \(-D_{w+1}/b\)
to \(t(w)\). Increasing this free digit by one moves the digit
we compute down by one modulo \(b\), provided the other contributions
stay fixed. At a much later multiple of \(w\), that change can
be read again. We will isolate several of these effects.

Following the digit recursion of Hong
\cite[\S\S2--4, especially (5)]{Hong}, we use a finite window.
For the use of overlapping paths to estimate correlations see also
\cite[\S\S4--5]{Survival}. Let \(N\) run through powers of two and take
\[
   N\le n<2N,\qquad m=\lfloor N^{4/5}\rfloor,\qquad
           L=\lceil C\log N\rceil
\]
with \(C=C(b,k)\) sufficiently large. Fix the digits of \(D\)
through \(m\). By \sect{concentrate} there are only \(O_{b,k}(1)\)
candidate prefixes of \(B\) through \(m\). For each candidate, run
the computation on the \emph{entire} free cylinder. In this computation
the digits of \(D\) after \(m\) are independent and uniform, even
though the candidate may be wrong.

Use a subscript \(\le m\) for a prefix extended by zeros and set
\(P=x-bS(D_{\le m})-H(B_{\le m})\). Compute successively for
\(m<w\le3N\), with \(\{\,\cdot\,\}\) denoting fractional part,
\begin{align}
 \widehat t(w)&=b^{w-1}P
  -\sum_{w\le i<w+L} b^{w-1-i} bD_i
  -\sum_{\substack{i>m,\ j\ge2\\w\le ji<w+L}}
              b^{w-1-ji}(\widehat B_i+bD_i)\pmod1,\label{rec}\\
 \widehat B_w&=\lfloor b\{\widehat t(w)\}\rfloor .\notag
\end{align}
Terms before \(w\) contribute integers. The first sum reads a
block of free digits. The second collects repetitions, and requires
only earlier computed digits since \(i<(w+L)/2<w\).

\begin{lemma}\label{errors}
For sufficiently large \(C\), outside a set in \(A_x\) of
\(\nu\)-measure \(O_{b,k}(N^{-2})\), the computation with the
true prefixes gives every \(B_w\) correctly through \(3N\).
The circular errors in \(\widehat t(w)\) are \(O_{b,k}(Nb^{-L})\).
\end{lemma}
\begin{proof}
Until the first wrong digit the omitted terms contribute at most
\[
     (q-1)\sum_{u\ge w+L}u b^{w-1-u}=O_{b,k}(N b^{-L}),
\]
since \(u\) has at most \(u\) divisors. There is no addition of
rounding errors from earlier steps, which use exact digits.

Put \(l=\lfloor L/2\rfloor\). For large \(C\) and \(N\) the bound is
less than \(b^{-1-l}\). A first failure at \(w\) requires \(t(w)\)
within that distance of a digit boundary \(j/b\). In the true row
the next \(l\) digits after \(B_w\) must then be all zero or all
\(b-1\). This includes either expansion at an exact boundary.

Fix \(D\) through \(w\). Only boundedly many prefixes of \(B\)
through \(w\) are possible, so those two tails put \(y=S(B)\)
in boundedly many intervals of length \(T_{w+l}=O_b(b^{-w-l})\).
By \lem{small} the probability is \(O_{b,k}(\eta^l)\), uniformly
in this free prefix. Average over the prefixes and sum over \(w\).
Taking \(C\) large enough makes \(N\eta^l=O(N^{-2})\).
\end{proof}

\subsection{How a prime isolates one choice}\label{isolating}

Write \(f=b^s u\) where \(s\ge0\) and \(b\nmid u\), even if \(b\)
is composite. With \(v=n+1+s\), the computed version of the summand
in \eqref{goal} is
\[
                 Z_n= I_n\,\ee(u\widehat t(v)).
\]
On the good set of \lem{errors} and for the true prefixes, the
error is \(O_{b,k,f}(Nb^{-L})\).

For a prime \(p\mid v\) in \(2L<p\le N^{1/10}\), let \(\ell=v/p\).
Then \(\ell>m\), and \(\widehat B_\ell\) appears with coefficient
\(-1/b\) in \(\widehat t(v)\). If we can vary \(D_{\ell+1}\)
without any other effect, the exponential gains a factor
\(\ee(u/b)\) per unit change. In the four-choice example \(b=k=2\)
this factor is \(-1\), so one fair bit gives exact cancellation.
For \(b=3,k=2\) the two phases are a third of a turn apart, and
their mean has modulus \(1/2\). We need many such factors.

\begin{lemma}\label{prime}
Let \(P(v)\) count the primes just specified. On each whole free
cylinder, for every candidate and all large \(N\),
\begin{equation}\label{factor}
       |\E Z_n|\le \theta^{P(v)},\qquad
       \theta=\left|\frac1k\sum_{d=0}^{k-1}\ee(ud/b)\right|<1 ,
\end{equation}
with the empty product interpreted as one.
\end{lemma}
\begin{proof}
Trace a use of an earlier digit in \eqref{rec} by a step
\(w\mapsto(w+h)/j\) with \(0\le h<L\), \(j\ge2\), and integer
output. Include a direct read of \(D_i\) in the second sum as one
such step. A chain with product \(F\) of its divisors reaches a
position in
\begin{equation}\label{path}
                      [v/F,v/F+L).
\end{equation}
This follows inductively from \((L+L)/j\le L\), as in Hong
\cite[Lemma~3]{Hong}. The first sum can then read up to \(L-1\)
positions farther, with \(F=1\) allowed at the start.

For \(F\ne p\) we have
\[
              |v/F-v/p|\ge v/(p(p+1))>3L ,
\]
so that route cannot reach \(D_{\ell+1}\). For \(F=p\) there is
only one step, and its offset must be divisible by \(p>L\), hence
zero. The step reads \(D_\ell\) and \(\widehat B_\ell\). Only the
calculation of \(\widehat B_\ell\) can use \(D_{\ell+1}\), and only
in its first sum.

\begin{samepage}
For example, take \(v=2640,\ L=5,\ p=11\) to illustrate
\eqref{path}. Division by 11 reads the block at 240 through 244.
The digit we vary is \(D_{241}\). For \(F\ge12\) the block
starts no later than \(2640/12+5=225\), and for \(F\le10\) it
starts at 264 or later.
\begin{center}
\includegraphics[width=.96\linewidth]{diagram.pdf}
\end{center}
\end{samepage}

The argument holds simultaneously for every selected prime.
None of the positions \(\ell+1\) belongs to the fixed word test
at \(n+1\). Condition on all free digits except these positions.
Increasing any one of them by one decreases \(\widehat t(\ell)\)
by \(1/b\), so decreases \(\widehat B_\ell\) by one modulo \(b\),
including at an exact boundary. This changes \(\widehat t(v)\)
by \(1/b\) modulo one, independently of all other selected digits.
Averaging over their \(k\) choices gives \eqref{factor}.
The terms for \(d=0,1\) differ because \(b\nmid u\).
\end{proof}

For uniform \(n\) on the dyadic interval, \(P(v)\) tends to infinity
in probability. Indeed
\[
          \mu=\sum_{2L<p\le N^{1/10}}\frac1p\longrightarrow\infty
\]
over primes by Mertens' estimate \cite[Theorem~2.15, (2.6)]{Petrow}.
The count has mean \(\mu+o(1)\) and variance at most \(\mu+o(1)\).
To see this, count multiples of each prime and each pair of distinct primes
with error \(O(1/N)\) in each probability. There are at most
\(N^{1/5}\) pairs. Chebyshev's inequality shows that \(P(v)<\mu/2\)
at only \(o(N)\) positions. At the others use \(\theta^{\mu/2}\).
Thus \(N^{-1}\sum_{N\le n<2N}|\E Z_n|=o(1)\) uniformly in the
cylinder and candidate.

\subsection{From an average over free digits to one record}\label{concentration}

We must control fluctuations around these means. All inputs to
\(Z_n\) beyond the fixed prefix lie in intervals of the form
\[
         [v/F-s,v/F+2L+a],\qquad 1\le F\le4N/m .
\]
The term \(F=1\) includes the word test. The upper bound on \(F\)
follows from \eqref{path} since each position reached exceeds
\(m\). For fixed \(n\), only
\(O_{a,s}((N/m)^3L)\) indices \(n'\) can have overlapping inputs.
Indeed for each \(F,F'\), the constraint
\(\left|v/F-(n'+1+s)/F'\right|\le 2L+a+s\) allows \(O_{a,s}(F'L)\)
integers \(n'\). This explains the long prefix. We need
\((N/m)^3\) much smaller than \(N\), while \(v/p\) still exceeds \(m\).

All other pairs have zero covariance on the whole cylinder.
For fixed \(1<t\le2\) we therefore have
\[
  \E\left|\frac1N\sum_{N\le n<tN}(Z_n-\E Z_n)\right|^2
             \ll_{a,s}\frac{(N/m)^3L}{N}\ll_{a,s} N^{-2/5}L .
\]
This is summable over the powers of two. For each fixed tolerance,
apply Chebyshev's inequality and take the union over the bounded
number of candidates on each cylinder. Multiply the resulting
bound by the cylinder probability and sum over cylinders. Only
now restrict to \(A_x\) and the correct candidate. There is no
division by a possibly small probability of admissibility.

By Borel--Cantelli and \lem{errors}, almost every admissible free
row has the required approximation and vanishing centered averages.
The means contribute \(o(1)\) as shown above. Take a countable
intersection over rational \(t\) and positive rational tolerances.
A finite rational mesh and the bound one on the original summands
give convergence uniformly in \(t\in[1,2]\). Summing completed
dyadic intervals and a final partial one proves \eqref{goal}.
Intersecting over \(W,f\) gives normality for almost every
admissible free row.

\section{Measuring all the representations}\label{measure}

One prefix of the free row costs probability \(k^{-n}\).
The corresponding record prefixes each occupy length \(q^{-n}\).
The identity \((q^{-n})^\alpha=k^{-n}\) tells us which
Hausdorff measure to use.

\begin{proof}[Proof of \thm{normal}]
Let \(\Phi:A_x\to C_x\) send \(D\) to \(z_q(B+bD)\), with
\(B\) determined by \(D\). The two base-\(q\) codings of a
terminating fraction cannot both give the prescribed sum. At
their first difference \(i\), one extra copy would be exchanged
for all \(q-1\) copies of each later term, and
\((q-1)\sum_{n>i} w_n>w_i\).

Each cylinder through \(n\) meets only \(O_{b,k}(1)\) possible
prefixes of \(B\) by \sect{concentrate}. Its admissible part
therefore maps into a bounded number of intervals of length
\(q^{-n}\). For any \(D'\subseteq A_x\), covering \(D'\) by
cylinders gives
\[
              \HH^\alpha(\Phi(D'))\ll_{b,k}\nu^*(D') .
\]
Here \(\nu^*\) denotes outer probability. Indeed any open set in
the sequence space is a disjoint union of prefix cylinders, which
we can subdivide to any required minimum depth. Outer regularity
now gives the bound. This proves finiteness and transfers the
exceptional null set of nonnormal records.

Conversely an interval of length \(q^{-n}\) meets at most three
closed base-\(q\) intervals of that length. Each corresponding
prefix of \(a\) fixes the free digits through \(n\), so the
preimage has probability at most \(3k^{-n}\). Cover \(C_x\) by
intervals, rounding their lengths up to the next power of \(q\),
to obtain
\[
              0<\nu(A_x)\ll_{b,k}\HH^\alpha(C_x).
\]
The strict inequality is \lem{positive}. Finally, at most \(O_{b,k}(k^n)\)
record prefixes occur, and covering the normal records by their own
prefix intervals gives the matching lower bound. By \lem{positive}
the same argument gives a positive measure of normal continuations
of every prefix leaving a strictly interior remainder.
\end{proof}

\section{Reading one choice from distant positions}\label{read}

We now turn to recovery. The proof works for any fixed integer
base \(b\ge2\) and for signed integer entries \(|a_n|\le M\),
where \(M\ge1\) is an integer. Let \(x=S_b(a)\). We want a
finite procedure which, given \(x\) and some entries of \(a\) far
out in the sequence, finds one earlier entry \(a_d\).
The observation positions must be chosen without knowing either
\(x\) or \(a\).

\begin{lemma}[Distant observations]\label{distant}
For fixed \(b,M\) and every sufficiently large \(d\), there are
nonempty finite sets of observation positions with arbitrarily large
minimum, each of size at most
\[
                      C_{b,M}\,2^{\omega(d)}\tau(d),
\]
from which \(a_d\) is determined given \(x\) modulo one.
Here \(\omega\) counts distinct prime factors and \(\tau\) counts
positive divisors. The positions and the rule work for all such
records simultaneously.
\end{lemma}

\subsection{Which integer must be recovered?}

Expand the denominators as in Erd\H{o}s \cite[pp.~63--64]{E48}.
Each \(a_i\) contributes at all multiples of \(i\), so with
\(F(n)=\sum_{i\mid n}a_i\),
\[
       x=\sum_{n\ge1}b^{-n}F(n),\qquad
       b^y x\equiv\sum_{j\ge1}b^{-j}F(y+j)\pmod1 .
\]
The series converge absolutely. Compare the readings at two
large positive integers \(y_+,y_-\). We want all contributions
from unobserved positions to cancel except at one depth \(J\),
where we choose \(b^J>2M\). For the four choices in base two
we can take \(J=3\). At that depth an integer is visible modulo
8 if the total error on the circle is less than \(1/16\).

Let \(P=p^a\) be the largest prime power dividing \(d\), with
\(p^a\Vert d\), and write \(d=Pm\). For each squarefree \(k\mid m\)
we aim to read, modulo \(b^J\), the difference
\begin{equation}\label{differ}
        F(e_+)-F(e_-),\qquad e_+=d/k,\quad e_-=d/(kp).
\end{equation}
This keeps just the divisors containing the full power \(P\).
For example, with \(d=6p\) and \(p>3\), the four differences are
\[
\begin{array}{c@{\qquad}l}
 k&F(e_+)-F(e_-)\\ \hline
 1&a_p+a_{2p}+a_{3p}+a_{6p}\\
 2&a_p+a_{3p}\\
 3&a_p+a_{2p}\\
 6&a_p .
\end{array}
\]
Subtract the middle two rows from the first and add the last.
In general, with \(\mu\) the M\"obius function,
\begin{equation}\label{mob}
     \sum_{k\mid m}\mu(k)\big(F(d/k)-F(d/(kp))\big)
       =\sum_{k\mid m}\mu(k)\sum_{c\mid m/k}a_{Pc}=a_d .
\end{equation}
We will round each individual difference to its residue \emph{before}
this addition. Thus the number of divisors of \(m\) will place no
demand on the accuracy of a reading.

\subsection{The input from the sieve}\label{sieve}

For a fixed progression \(y\equiv s\pmod W\), put
\(g_j=\gcd(s+j,W)\). We want every divisor of \(y+j\) that does
not divide \(g_j\) to be large enough to observe far away.
We also need to keep the number of these divisors bounded as \(y\)
moves out. The following is the part of \cite[Lemma~3 and
Appendix~A]{Large} we use. The progression sieve in that paper
builds on \cite[Lemma~5]{Variation} and Hong
\cite[Lemma~3]{Layers}.

\begin{lemma}[Choice of a reading]\label{sample}
Fix \(1\le J\le H\). Suppose \(W\) is divisible by all primes
through \(4H\) and
\[
   \gcd((y+j)/g_j,W)=1\quad(1\le j\le H)
                  \quad\text{for every } y\equiv s\pmod W .
\]
Assume also
\begin{equation}\label{tailhyp}
 g_j\le j\,U_0(j)\quad(j>H),\qquad
 U_0(j)=j(j+1)(j+2)^{3+\lceil\sqrt{3j}\rceil}.
\end{equation}
For every sufficiently large \(X\) one can choose such a \(y\)
in \((X,2X]\) with the following properties.
For \(1\le j\le H\), write \(y+j=g_jR_j\). Every prime factor
of \(R_j\) exceeds \(X^{\rho_H}\), and the number of prime factors
of \(R_j\), counted with multiplicity, is at most \(D_H\), where
\(\rho_H>0\) and \(D_H<\infty\) depend only on \(H\).
In addition,
\begin{equation}\label{taubound}
             \sum_{j>H} b^{-j}\tau(y+j)\le C\,2^{-3H/4}
\end{equation}
with \(C\) absolute. The threshold for \(X\) may depend on all the
fixed data.
\end{lemma}
\begin{proof}
Use part (i) of the cited lemma with
\(\rho_H=1/(2^{22}(H+1)^3)\) and \(D_H=\lceil2/\rho_H\rceil\).
By part (iii), the mean of \(\tau(y+j)\) on its sample is
\(O(2^{j/4})\) for every \(j>H\), with an absolute constant.
Sum against \(b^{-j}\le2^{-j}\), and choose a member with tail
at most the mean.
\end{proof}

\subsection{Matching the unobserved divisors}\label{match}

We arrange \(g_J=e_+\) in one progression and \(g_J=e_-\) in
the other, with exactly the same \(g_j\) for all other
\(1\le j\le H\). The idea of changing just one prime coordinate
by \(p^{a-1}\lfloor p/2\rfloor\) is due to Ringer
\cite[Appendix~F.11.1, p.~134]{Ringer}. See also
\cite[\S5.1, Lemma~9]{Powers} for its use at successive record
prime powers. Here the position \(d\) is specified in advance.
We must control the later terms uniformly even when \(d\)
has many small prime factors.

For now let \(H>2J\) and \(P>4H\). Take as the primes of \(W\)
all those through \(4H\) and all divisors of \(dJ\) that are prime.
For a prime \(l\mid dJ\), prescribe \(y+J\) to be congruent to
a representative \(z_l\) modulo a high power of \(l\). For the
desired \(e=e_+\) or \(e_-\), put \(u=v_l(e)\) and use
\[
 z_l=
 \begin{cases}
       (Jl+1)l^u,&u>0,\\
       Jl+\lfloor l/2\rfloor,&u=0 .
 \end{cases}
\]
On the minus side at \(p\) use instead
\(z_p=(Jp+\lfloor p/2\rfloor)p^{a-1}\).
At all other primes of \(W\) prescribe \(y\equiv0\) locally.
Each \(z_l+j-J\) for \(1\le j\le H\) is positive. Take the
exponent in \(W\) larger than all the required valuations on both
sides, including those of \(j\) at unmodified primes. The Chinese
remainder theorem now gives the two progressions and the
coprimality required in \lem{sample}.

At \(j=J\) the prescribed valuations give \(g_J=e\). At the other
positions only the prime \(p\) could cause a difference. On the
plus side \(z_p\) is a multiple of \(P\). On the minus side it is
at distance at least \(P/3\) from any multiple of \(P\), and still
divisible by \(p^{a-1}\). If \(0<|t|=|j-J|<P/3\), both valuations
of \(z_p+t\) are \(v_p(t)\). For \(v_p(t)<a-1\) this follows by
divisibility. For \(v_p(t)=a-1\) the distance bound prevents an
increase on the minus side. This proves the required agreement.

For every positive \(j\ne J\), including \(j>H\), we claim the
bound
\begin{equation}\label{growth}
                    g_j\le\exp\big(O_J(\log^2(2j))\big).
\end{equation}
To see the uniformity in \(d,k\), write \(t=j-J\). Unmodified
primes contribute a divisor of \(j\). At a modified prime \(l\)
with \(u>0\), a contribution requires \(l\mid t\). If
\(l^u>|t|\), the contribution divides \(|t|\). Otherwise
\(z_l+t\ll_J (1+j)^2\), since \(l\le l^u\le|t|\). This bound
includes the special minus representative. For \(u=0\), an odd
contributing \(l\) divides \(2t-1\), so \(z_l+t\ll_J1+j\).
The prime 2 with \(u=0\) satisfies this last bound directly.
Thus the modified primes contributing divide \(2t(2t-1)\), with
only \(O_J(\log(2j))\) possibilities. Each contributes at most
a fixed power of \(2j\) up to a factor depending on \(J\).
This proves \eqref{growth}.

\subsection{Rounding the differences}\label{rounding}

\begin{proof}[Proof of \lem{distant}]
Choose \(J\) as above. Now choose \(H>2J\) large enough that
\eqref{growth} implies \eqref{tailhyp} for every \(j>H\), and
\[
                      2MC\,2^{-3H/4}<1/(2b^J)
\]
with \(C\) from \eqref{taubound}. This choice precedes \(d\).
All sufficiently large \(d\) have \(P>4H\), since the others
divide \(\operatorname{lcm}(1,\ldots,4H)\). Fix such a \(d\).
Only now, with the finitely many progressions fixed, take \(X\)
arbitrarily large and apply \lem{sample} to each.

For one reading observe all the entries with indices
\[
                c v,\qquad c\mid g_j,\quad 1<v\mid R_j,
                         \qquad 1\le j\le H .
\]
By coprimality these account for precisely the divisors missed
by \(F(g_j)\). From the observations form the known quantity
\[
       C_y=\sum_{j=1}^H b^{-j}
                \sum_{\substack{c\mid g_j\\1<v\mid R_j}} a_{cv}.
\]
The two readings at \(y_+,y_-\) for a fixed \(k\) therefore give
\[
  \norm{(b^{y_+}-b^{y_-})x-(C_{y_+}-C_{y_-})
                 -\frac{F(e_+)-F(e_-)}{b^J}}
       <\frac1{2b^J},
\]
where the norm is distance to the nearest integer. The error comes
only from the two tails, since the other \(F(g_j)\) cancel.
The nearest point of the grid \(b^{-J}\Z/\Z\) gives \eqref{differ}
modulo \(b^J\). Apply \eqref{mob}. Since \(b^J>2M\), the residue
of \(a_d\) specifies a unique integer in \([-M,M]\) for these data.

All observed positions exceed \(X^{\rho_H}\), and \(R_j>1\)
for large \(X\). Each reading uses at most
\(2^{D_H}\sum_{j\le H}\tau(g_j)\) entries. By \eqref{growth} the
noncentral terms are bounded in terms of \(H,J\). At the centre
\(g_J\mid d\). Summing over the two signs and the squarefree
divisors of \(m\) gives the stated bound.
\end{proof}

\subsection{Recovering the seventeenth choice}\label{example}

Here is a finite example with the sum fixed at \(1/2\). We give
the numbers so that the rounding step can be checked without
estimating the constants in the sieve. Use
\[
             y_+=56\,080,\qquad y_-=776\,800,\qquad H=12 .
\]
For \(1\le j\le12\) take \(g_j\) to be the largest divisor of
\(y+j\) with all its prime factors at most 17. Direct factorization gives
\begin{center}
\begin{tabular}{@{}l*{12}{r}@{}}
\toprule
\(j\)&1&2&3&4&5&6&7&8&9&10&11&12\\
\midrule
\(g_j\) at \(y_+\)&1&78&17&28&15&2&1&72&11&10&21&4\\
\(g_j\) at \(y_-\)&1&78&1&28&15&2&1&72&11&10&21&4\\
\bottomrule
\end{tabular}
\end{center}
We observe the multiplicities at the divisors of \(y+j\) having a
prime factor greater than 17. For instance \(56\,083=17\cdot3299\) and
3299 is prime. At that place we read \(a_{3299}\) and \(a_{56\,083}\),
leaving \(a_1+a_{17}\) unobserved. In all there are 165 distinct positions,
all later than 17. At the third place the difference of the
unobserved contributions is \(F(17)-F(1)=a_{17}\).
Both \(2^{y_\pm}x\) are integers. Thus we need only round
\(C_{y_-}-C_{y_+}\) modulo one to the nearest eighth.

Indeed, summing the divisor counts through \(j=39\) and bounding
\(\tau(y+j)\) by \(y+j\) thereafter gives
\[
  3\sum_{y\in\{y_+,y_-\}}
   \left(\sum_{j=13}^{39}\frac{\tau(y+j)}{2^j}
                   +\frac{y+41}{2^{39}}\right)
       =\frac{2\,922\,476\,811}{274\,877\,906\,944}<\frac1{16}.
\]
For a concrete example, \texttt{checks/verify.py} in the
\hyperref[verification]{verification archive} constructs a record
through position \(776\,812\) and certifies that it admits a normal
continuation to \(1/2\). Using only the 165 observations gives
\[
      C_{y_-}-C_{y_+}=\frac{48\,221-23\,137}{4096}
                        \equiv\frac{508}{4096}\pmod1 .
\]
The nearest eighth is \(512/4096=1/8\), so \(a_{17}=1\).
The error bound works for every record of sum \(1/2\), regardless
of its frequencies.

\section{One observation set for countably many totals}\label{universal}

For a record of sum zero, \lem{distant} has an immediate consequence.
If \(c_d\ne0\), every observation list for \(d\) must contain a
nonzero entry. Otherwise the record and the all-zero record
would agree on the list. For a general prescribed sum, observing
only zeros may force a digit other than zero. We will use these
predictions to handle a countable set of totals at once.

\begin{theorem}\label{all}
Fix a countable set \(T\subset\R\) and a function \(h(X)\to\infty\).
There is an infinite \(U\subseteq\N\) containing \(2\), with
\(U(X)\le h(X)\) eventually, such that for every integer \(b\ge2\)
and every bounded integer sequence \(c\) of infinite support,
\begin{equation}\label{rational}
 S_b(c)\in T\quad\Longrightarrow\quad
 \liminf_{X\to\infty}
       \frac{\#\{n\in U:n\le X,\ c_n\ne0\}}{U(X)}>0 .
\end{equation}
For this same \(U\), in any fixed integer base \(b\) and with digits
\(0,\ldots,M\), the exact sum and the first \(\max(6,M)\) digits,
together with the observations on \(U\) subject to a vanishing
proportion of errors, determine the entire record.
\end{theorem}

\begin{proof}
Adjoin zero to \(T\). We first describe countably many families of
observation lists. The lists in each family have bounded size and
arbitrarily large minimum. Our aim is that the support of every
record covered by \eqref{rational} meets \emph{every list of at least
one family}.

\smallskip\noindent
\emph{Predicting a tail from zero observations.}
Fix \(b\), an integer bound \(M\ge1\) and a total \(x\in T\).
For each sufficiently large \(d\) take the lists in \lem{distant}.
Label each by the forced value of \(c_d\) for records with
\(|c_n|\le M\), sum \(x\) and all entries on the list zero.
By the lemma this value is unique if such a record exists.
Use the label \(*\) if none exists.

Only finitely many labels are possible for each \(d\). Choose a
label \(t_d\) occurring on lists with arbitrarily large minimum and
retain the lists of that label as one family. If the positions
with \(t_d\in\Z\setminus\{0\}\) are infinite, include one more
family consisting of the singletons \(\{d\}\) at those positions.

Consider an actual record of infinite support for this triple.
If \(c_d\ne t_d\) for any of the chosen predictions, including a
label \(*\), its support must meet every list of that family.
If it agrees with all predictions, the predicted tail itself has
infinite support. The singleton family then exists and the record
meets every one of its lists. This proves the desired property.
Repeat for all triples. Only countably many families arise, even
when uncountably many records give a single total.

\smallskip\noindent
\emph{Allocating positions.}
Enumerate these families by \(i=1,2,\ldots\) and let \(B_i\ge1\)
bound the size of a list from family \(i\). Start with position 2.
At stage \(n\ge1\), for each \(i\le n\), append
\(\lfloor 2^{n-i}/B_i\rfloor\) lists from family \(i\).
Place each new list entirely beyond the preceding positions.
We add at most \(2^n\) positions at stage \(n\), so there are at
most \(2^{n+1}\) through that stage. Place the first new position
so far out that \(h(X)\ge2^{n+1}\) from then on. This gives the
required sparsity even for nonmonotone \(h\).

If a support meets every list of family \(i\), then at any point
in stage \(n>i\) the preceding complete stage alone accounts for
at least \(\lfloor 2^{n-1-i}/B_i\rfloor\) distinct hits.
Dividing by \(2^{n+1}\) gives lower relative density at least
\(2^{-i-2}/B_i\). The same estimate applies between stages.
This proves \eqref{rational}. Taking \(T\) to be the real algebraic
numbers and setting the entries on \(U\) equal to zero proves
\hyperref[deletion]{Corollary~\ref*{deletion}}.

\smallskip\noindent
\emph{Resolving finite differences.}
Two records compatible with the observations and the same sum
have difference \(c\) of sum zero, with nonzero entries of relative
density zero in \(U\). Since \(0\in T\) after enlargement,
\eqref{rational} forces \(c\) to have finite support.
If the last difference occurs at \(d>\max(6,M)\),
Zsigmondy's theorem \cite[Satz~5, p.~283]{Zsig} supplies a prime
dividing \(b^d-1\) at which \(b\) has order \(d\). This prime
exceeds \(M\) and divides no earlier denominator. Clearing the
denominators in \(S_b(c)=0\) with their least common multiple
forces it to divide \(c_d\), which is impossible. Agreement
through \(\max(6,M)\) now suffices.
\end{proof}

The construction depends on the prescribed set \(T\) and asserts
existence. There is no need to decide effectively whether a given
list of zeros is compatible with \(x\). The recovery conclusion
works at every real total, including those outside \(T\), since
it only uses the difference of two records.

\subsection{The one protected observation in base two}\label{finite}

\begin{proof}[Proof of \thm{recovery}]
Take \(U\) from \thm{all}. If \eqref{lower} fails, that theorem
and its primitive-divisor argument reduce the difference to
\[
        c_1+\frac{c_2}{3}+\frac{c_3}{7}+\frac{c_4}{15}
             +\frac{c_5}{31}+\frac{c_6}{63}=0,\qquad |c_i|\le3 .
\]
The prime 31 forces \(c_5=0\) and 5 forces \(c_4=0\).
Since \(c_2=0\), the remaining equation is
\(63c_1+9c_3+c_6=0\). The last two terms have total absolute
value at most 30, forcing \(c_1=0\), then \(c_3=c_6=0\).
\end{proof}

For the particular sum \(1/2\) there is a little more flexibility.
Both first entries must be zero. The equation then reduces to
\(21c_2+9c_3+c_6=0\), which with \(|c_i|\le3\) has only the
nonzero solutions \(\pm(1,-2,-3)\) in positions \(2,3,6\).
Protecting any one of those positions suffices at this sum.
Only position 2 works on its own for all sums, by \sect{protect}.

For the alphabet \(\{0,1,2\}\) we need no protected observation.
Indeed the same calculation gives \(63c_1+21c_2+9c_3+c_6=0\).
Reduction modulo 3 forces \(c_6=0\), reduction modulo 7 then gives
\(c_3=0\), and \(3c_1+c_2=0\) forces both entries to vanish.

Even with these three choices, \(1/2\) has continuum many representations.
To see this, add two binary rows using indices after 1. By
\lem{K}, \(K_1\) has measure \(1/2\), so the set of \(y\) with
\(y,1/2-y\in K_1\) has positive measure. Indeed in \([0,1/2]\)
the two requirements remove length at most \(2(T_1-1/2)<1/2\).
For a fixed resulting record each occurrence of 0 or 2 fixes
the corresponding bit of the first row. There must be infinitely
many such occurrences, since an eventual tail of ones would make
\(E_2\) rational, contrary to Erd\H{o}s \cite[p.~63]{E48}.
The set of splittings producing a single record therefore has
measure zero by \lem{K}. With this nonatomic distribution on
records, every positive-measure prefix has two disjoint extensions
of positive measure. Iterating and using compactness gives the
continuum assertion. This argument makes no claim about normality
on three symbols.

\clearpage
\section{Which ordinary expansions can be normal?}\label{geometric}

For comparison, replace the Lambert weights by geometric weights.
Given \(q\ge2\) and a real base \(1<\beta<q\), write
\[
    G_\beta(a)=\sum_{i\ge1} a_i\beta^{-i},\qquad
    C^{\rm geom}_x=\{z_q(a):a\in\Da_q^\N,\ G_\beta(a)=x\}.
\]
The target \(x\) is interior if \(0<x<(q-1)/(\beta-1)\).
For integer bases we use the same numbers of choices as in
\thm{normal}. For the second family the base is an irrational
root of the alphabet size, as in the binary example \(\sqrt2\).

\begin{proposition}\label{geo}
For every interior target \(x\) the following statements hold.
\begin{enumerate}
\item[(i)] If \(\beta=b\) and \(q=bk\) with \(b,k\ge2\) integers,
a normal coding exists if and only if \(\{x\}\) is normal in base \(b\).
\item[(ii)] If \(\beta=q^{1/r}\) is irrational for an integer \(r\ge2\),
a normal coding always exists.
\end{enumerate}
In both cases, for \(\gamma=1-\log\beta/\log q\),
\[
            0<\HH^\gamma(C^{\rm geom}_x)<\infty .
\]
Whenever a normal coding exists, the nonnormal codings have
\(\HH^\gamma\)-measure zero.
\end{proposition}

\subsection{Integer bases}

\begin{proof}[Proof of (i)]
Use \(a_i=B_i+bD_i\) and the free law \(\nu\) from \sect{splitting}.
Unlike the Lambert calculation, this one has no terms at multiples
of the earlier positions. The constraint is \(z_b(B)=x-bG_b(D)\). Thus
\begin{equation}\label{geomid}
    \ee(f b^n z_b(B))=\ee(f b^n x)\,\ee(-f b^{n+1}G_b(D))
                     \qquad(f\in\Z).
\end{equation}
The second factor depends only on digits after \(n+1\).
Keeping \(D_{n+2},\ldots,D_{n+l+1}\) there incurs error
\(O_{b,k,f}(b^{-l})\), uniformly in \(n\). This lets us transfer
the frequency test of \sect{test} in both directions.

Suppose first that \(a\) is normal. For \(f\ne0\) the left side
of \eqref{geomid} has average zero in the limit even when multiplied
by any fixed function of a finite block of \(D\) starting at
\(n+1\), by \eqref{goal} and linearity. Multiply by the conjugate
of the truncated second factor, average and then let \(l\to\infty\).
We obtain a vanishing average for \(\ee(f b^n x)\) for every
\(f\ne0\). Weyl's criterion gives uniform distribution of
\(\{b^n x\}\), equivalent by the base-\(b\) intervals to normality
of \(\{x\}\).

Conversely suppose \(\{x\}\) is normal in base \(b\).
Given a bounded function \(A\) on words of length \(l+1\), put
\(A_n=A(D_{n+1},\ldots,D_{n+l+1})\).
Then for \(\nu\)-almost every \(D\), for each \(f\ne0\),
\[
              \frac1M\sum_{n<M}\ee(f b^n x) A_n\longrightarrow0 .
\]
Indeed \(\E A_n\) is constant, so its contribution tends to zero
by normality. After centering, disjoint blocks have zero covariance,
and the second moment of the average is \(O_{l,A}(1/M)\).
Use Chebyshev and Borel--Cantelli at \(M=j^2\) and boundedness
between successive squares.

Apply this to the truncated second factor of \eqref{geomid}
times \(I_n\), with \(l\) at least the length of the word.
Let \(l\to\infty\) and intersect over the countably many tests.
We obtain \eqref{goal} on the admissible set
\(0\le x-bG_b(D)\le1\), up to a null set, and hence normality.

The admissible set has positive probability by the interval step
of \lem{positive} with \(w_i=b^{-i}\). Indeed the same placement
\eqref{place} works, now with no error from the first two weights
and no gaps to remove. Given \(D\) through \(n\), the possible
values of \(x-bG_b(D)\) lie in an interval of length \(O_{b,k}(b^{-n})\).
This interval meets only boundedly many closed base-\(b\) intervals
of length \(b^{-n}\). Allow both expansions at ambiguous endpoints.
The two covers in \sect{measure} still apply. Each free prefix
gives a bounded number of record intervals of length \(q^{-n}\),
and each record prefix fixes a free prefix of probability \(k^{-n}\). They give the measure assertions
with \(\gamma=\log k/\log q\).
\end{proof}

\subsection{Irrational roots and a question of Baker and Kong}

Baker and Kong \cite[\S6, p.~28 of the accepted manuscript]{BK}
ask for an iterated function system in which every interior point
has a normal coding. For example, take the two maps
\(t\mapsto t/\sqrt2\) and \(t\mapsto(t+1)/\sqrt2\).
A coding of \(x\) amounts to binary choices \(a_n\) satisfying
\(x=\sum_{n\ge1} a_n 2^{-n/2}\). The odd and even digits give
two ordinary binary expansions \(u\) and \(v\) with
\[
                    x=\sqrt2\,u+v,\qquad 0\le u,v\le1 .
\]
Nistal \cite[\S1]{Nistal} uses such interleaving to obtain equal
frequencies of single digits. For blocks we need joint distribution.
Here every nonzero integer linear combination of \(u,v\) has
nonzero slope as a function of \(u\). Thus there is no constant
direction like the one that detected \(x\) in (i).

\begin{proof}[Proof of (ii)]
Group consecutive digits into columns of length \(r\). Set
\(u_j=\sum_{m\ge1}a_{mr-j}q^{-m}\) for \(0\le j<r\). We need
\[
                   x=u_0+\beta u_1+\cdots+\beta^{r-1}u_{r-1}.
\]
The section of the unit cube meets its interior, since we can take
all \(u_j=x/(\sum_{i=0}^{r-1}\beta^i)\). Solve for \(u_0\).
Every nonzero integer linear combination \(\sum_j f_j u_j\) is
nonconstant on the resulting parameter domain. Otherwise
\(f_j=f_0\beta^j\) for all \(j\), impossible at \(j=1\) for
\(f_0\ne0\).

A nonconstant affine function sends parameter volume to an
absolutely continuous measure, by slicing along any coordinate
with nonzero coefficient. Weyl's metric theorem
\cite[pp.~344--346]{Weyl} applied to \(q^n\) therefore gives,
for almost every parameter, uniform distribution modulo one of
\(q^n\sum_j f_j u_j\) for every such integer vector \(f\).
The vector criterion gives joint uniform distribution, hence the
uniform frequencies of all blocks of consecutive columns.
A word of length \(s\), starting at a given offset within a column
and meeting \(l\) columns, has \(q^{rl-s}\) completions of those
columns, each of frequency \(q^{-rl}\). Thus its frequency is
\(q^{-s}\) at each offset and hence overall.

Finally a parameter cube of side \(q^{-n}\) meets boundedly many
prefixes through \(n\) in every row, since \(u_0\) is affine.
Allowing both expansions at endpoints, the corresponding records
lie in boundedly many intervals of length \(q^{-rn}\).
Conversely an interval of that length meets at most three record
intervals for \(n\) full columns, each fixing a parameter box
of volume \(q^{-(r-1)n}\). The covering argument of
\sect{measure} gives the result with \(\gamma=1-1/r\).
Boundary faces and ambiguous row coordinates lie over countably
many null hyperplanes, so even all their codings together have
zero \(\HH^\gamma\)-measure.
\end{proof}

For \(q=2\), the bases \(2^{1/r}\) tend to 1 and give the specific
systems requested in \cite[\S6]{BK}. Whether every base in a
whole right neighborhood of 1 works for binary digits is the
question attributed to Kempton by Baker \cite[Remark~7.4 in the
preprint]{Baker}. These examples leave that question open.

\clearpage
\phantomsection\label{verification}\section*{Verification}

On 1 January 2027 an AI reviewer audited the original 15-page
manuscript, proposed three extensions and then checked the mathematics,
exposition and finite calculations of the 17-page revision.
The proofs have not been formally verified.

The archive \texttt{normal-lambert-expansions-checks.zip} includes
the code and the expected output for the finite examples.
The Python program \texttt{checks/verify.py} checks the prefix and gap estimates, the short relations
in \sect{finite}, matched divisors and M\"obius inversion. It runs
\(1\,706\) comparisons with three isolated inputs in \lem{prime}
and checks \(27\,776\) integer-base shift identities in \sect{geometric}.
For \sect{example} the program uses the full prefix to certify that
the record can be continued and to check the answer. Recovery itself
uses only the 165 observations and the sum. All checks use integer
or rational arithmetic. The limiting results rely on the proofs.

\end{document}